\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.94in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Signed and unsigned contacts between blue clusters in the two-dimensional Edwards-Anderson model},pdfauthor={Yan Ru Pei},pdfkeywords={Edwards-Anderson model, spin glass, site overlap, blue clusters, bond covariance}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\HS}{\mathrm F}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\tr}{tr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Signed and unsigned contacts between blue clusters in the two-dimensional Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026}
\begin{document}
\maketitle
\begin{center}\small\DOI{10.5281/zenodo.25117659}\end{center}
\begin{abstract}
In two independent equilibrium spin configurations with the same disorder, consider a bond across which the site overlap changes sign. Count it if both endpoints reach a distant boundary by blue paths. We study these contacts in free squares with Gaussian or symmetric unit couplings at fixed positive temperature. For contacts in a central square of side $r$ with paths to the rim of a square of side $3r$, a bounded moment of any order above $1/2$ of the count divided by $r$ suffices for absence of site order if it holds along infinitely many dyadic scales. A second test permits cancellations in a single weighted sum of the signed contacts. It follows by comparing the covariance matrix of the bond means conditional on the rim spins with the second moment matrix of the contact vector. We also bound the mean contact count by a constant times the sum of $r$ and the conditional entropy of the contact set, even when the vertices reaching the rim and one replica on them are known. For unit couplings, summing estimates obtained by deleting each possible contact set separately can incur an exponential loss in the area. The required low-temperature bounds in the original measure remain open.
\end{abstract}

\section{Introduction}

When two neighboring sites have opposite overlap signs, one replica satisfies their bond and the other does not, almost surely. This is a local disagreement. To test for an effect at distance $r$, we require a path of open blue bonds from each endpoint to the boundary of a surrounding square. We use the blue bonds of the Chayes--Machta--Redner representation \cite{CMR,MNS}. The two paths necessarily belong to different clusters.

How many such contacts are needed if the site overlap has a nonvanishing second moment? We first give tests based on the count and on a weighted signed sum. We then ask whether a large set of contacts can be easy to locate. Up to a cost proportional to the perimeter, the mean count forces uncertainty about the locations, even after revealing the disorder, the vertices that reach the rim and one spin on each such vertex. All three estimates use the original Gibbs measure, with the rim spins sampled in equilibrium.

\subsection{Model and observables}
Let $\Lambda_L=\{1,\ldots,L\}^2$, $V=L^2$, and orient its nearest-neighbor edges upwards and to the right. For $e=xy$ put $X_e(\sigma)=\sigma_x\sigma_y$. With no field and free boundaries the law of $\sigma\in\{-1,1\}^{\Lambda_L}$ is
\[
 \mu_J(\sigma)=Z_J^{-1}\exp\Big(\beta\sum_e J_e X_e(\sigma)\Big).
\]
Throughout, $0<\beta<\infty$ is fixed. The $J_e$ are independent standard Gaussians or independent uniform signs. Write $\E$ for their average and $\av{\cdot}$ for expectation at fixed $J$, including replica and auxiliary sampling when present. Take $\sigma,\tau$ independently from $\mu_J$. Put
\[
 q_x=\sigma_x\tau_x,\quad R=V^{-1}\sum_x q_x,\quad
 P_L=V^{-2}\sum_{a,b}\E|\av{\sigma_a\sigma_b}|.
\]
Our tests give sufficient conditions for $P_L\to0$, equivalent to absence of site order in the sense $\E\av{R^2}\to0$, since
\[
 P_L^2\le \E\av{R^2}=V^{-2}\sum_{a,b}\E\av{\sigma_a\sigma_b}^2\le P_L .
\]

Tile the lattice by translates $A$ of $\{1,\ldots,r\}^2$ by $r\mathbb Z^2$. Keep a tile when the corresponding translate $Q_A$ of $\{1-r,\ldots,2r\}^2$ lies in $\Lambda_L$. Its rim is the outermost layer of $Q_A$. Let $I_A$ be the $2r^2$ edges with tail in $A$. Given the replicas, open each edge $f$ in $Q_A$ independently with probability
\[
 1-\exp(-4\beta |J_f|)
 \quad\text{if } J_f X_f(\sigma)>0\text{ and }J_f X_f(\tau)>0 ,
\]
and otherwise leave it closed. These open edges are called blue. Along every blue path $q$ is constant. For $e=xy\in I_A$ let $A_e$ denote the event that $q_x\ne q_y$ and that both $x$ and $y$ reach the rim by blue paths in $Q_A$. Paths of length zero are allowed. Define
\[
 v_e=X_e(\sigma)\mathbf 1_{A_e},\qquad
 N_A=\sum_{e\in I_A}\mathbf 1_{A_e}=\norm{v}^2 .
\]
Here $v$ is indexed by $I_A$ and depends on the tile. No common choice of auxiliary randomness for different tiles is needed.

For any tile observable $Y_A$ write
\[
 \mathcal M_{r,L}(Y)=\frac{r^2}{V}\sum_A\E\av{Y_A}.
\]
The total weight is at most one and tends to one at fixed $r$ as $L\to\infty$. In particular the two tests below average over positions and disorder before taking the volume limit.

\subsection{Two tests for absence of order}

\begin{theorem}[Unsigned contacts]\label{thm:unsigned}
Let $1/2<\alpha<1$, $r_j=2^j$, and
\[
 b_j=1+\limsup_{L\to\infty}\mathcal M_{r_j,L}\big((N_A/r_j)^\alpha\big).
\]
Then
\begin{equation}\label{eq:unsigned}
 \sum_{j\ge0} b_j^{-1/(2\alpha-1)}=\infty
 \quad\Longrightarrow\quad P_L\longrightarrow0.
\end{equation}
In particular a bounded moment of $N_A/r_j$ of any fixed order above $1/2$ along infinitely many scales suffices.
\end{theorem}

For the last assertion one can lower the moment order by H\"older's inequality. For example, a bound of order $\sqrt{(1+j)\log(2+j)}$ on the $3/4$ moment at every scale already suffices. There is also an endpoint test for $\sqrt{N_A/r_j}$. At each fixed cutoff, take the volume limit superior of the mean excess over the cutoff, then the supremum over a fixed infinite set of scales. It suffices that this tend to zero as the cutoff tends to infinity, as in \eqref{eq:ui}.

Let $m_e=\av{X_e}$, and write $J^e$ for the coupling vector with the sign of $J_e$ reversed. Use the following weights for the signed sum:
\begin{equation}\label{eq:weights}
 w_e=\begin{cases}
 m_e & \text{for Gaussians},\\[2pt]
 J_e\big(\cosh(2\beta)+\rho_e^{-3}\big)/\sinh(2\beta)
     & \text{for uniform signs},\quad \rho_e=Z_{J^e}/Z_J .
 \end{cases}
\end{equation}
For unit couplings $\rho_e=\cosh(2\beta)-J_e m_e\sinh(2\beta)$. Both weights are therefore available from ordinary bond means and the couplings.

\begin{theorem}[Signed contacts]\label{thm:signed}
Let $S_A=\sum_{e\in I_A} w_e v_e$ and
\[
 d_j=1+\left(\limsup_{L\to\infty}
      \mathcal M_{r_j,L}\big((S_A/r_j)^2\big)\right)^{1/2}.
\]
Then
\begin{equation}\label{eq:signed}
 \sum_{j\ge0}d_j^{-1}=\infty
 \quad\Longrightarrow\quad P_L\longrightarrow0 .
\end{equation}
\end{theorem}

Thus a root mean square of order $r\log r\log\log r$ for the signed sum suffices. The sum has mean zero at fixed disorder by replica exchange. As one example of the distinction between the observables, $N_A$ could be large while positive and negative terms in $S_A$ nearly cancel. We do not establish such cancellation or either of the required growth estimates at low temperature.

\subsection{How much information is in the contact set?}

Suppose an observer knows which vertices reach the rim, but cannot see the blue paths inside the core. Can the observer locate the contacts? Let $T$ be the set of vertices reaching the rim in $Q_A$ and let $W=T\cap A$. Write $\mathcal C_A$ for the set of contacts with \emph{both} endpoints in $A$. Thus $N_A-2r\le|\mathcal C_A|\le N_A$. Give the observer the following data $Y_\sigma$:
\begin{itemize}
\item the disorder $J$ and the vertex set $T$,
\item both spin configurations, in order, outside $A$, and all blue indicators in $Q_A$ except those on edges internal to $A$,
\item the spins of $\sigma$ on $W$.
\end{itemize}
Use natural logarithms for Shannon entropy. We prove in Section~\ref{sec:entropy} that
\begin{equation}\label{eq:introentropy}
 \E\av{N_A}\le K_\beta\bigl(r+H(\mathcal C_A\mid Y_\sigma)\bigr).
\end{equation}
The entropy averages the conditional distribution over all the observations, including the disorder. In particular, a mean conditional entropy per tile of order $r\log r\log\log r$ suffices for absence of site order if the estimate holds at all large dyadic scales after the volume limit superior. This entropy estimate, like the two moment estimates, is open at low temperature.

The mechanism is a comparison between the two original spin configurations and two identical copies of either one. A contact away from the core boundary can supply an extra edge to a path reaching that boundary in one of the two comparisons. We quantify the increase in the probability of reaching the boundary, including at vertices where paths branch. The exponential bound in Section~\ref{sec:entropy} compares the count with the negative log probabilities assigned to the actual set by a prediction rule, applied once in each replica order. Taking the true conditional probabilities and using Jensen's inequality gives \eqref{eq:introentropy}. The first-moment form of the truncation argument then gives the site conclusion.

\subsection{Proof strategy and context}

Machta, Newman and Stein \cite{MNS} studied relative densities of large clusters as a signature of order. In two dimensions M\"unster and Weigel \cite{MW} investigated cluster sizes and wrapping numerically. In periodic local limits the spatial mean of $q$ has positive second moment exactly when the following density difference does \cite[Theorem~1]{Imbalance}. Take the spatial density of sites in infinite blue clusters with $q=+1$ and subtract the corresponding density for $q=-1$. Here we work at finite scales and ask about edges between two clusters that both reach a specified rim.

The starting point is the sensitivity of a spin pair to changes of couplings on any separating cut \cite{Site,Rim}. A sum of bond products on a succession of cuts detects this sensitivity. Projecting those products onto distant rims preserves the relevant covariance. For the first replica, let $U$ be its rim spins. At fixed disorder the centered predictions are $g_e=\av{X_e\mid U}-m_e$. The bond point-to-set test of \cite[Theorem~1]{Rim} uses the sum of $\av{g_e^2}$ over the core. The full matrix also retains the off-diagonal terms $\av{g_e g_f}$. We use two different ways of estimating that projection.

For the unsigned estimate, half the difference of bond products in two replicas projects onto the signed contact vector by the cluster-flip symmetry. We split this vector according to its size. To charge the exceptional part only its first absolute moment, we decompose a bounded two-spin observable into differences of conditional expectations on nested exteriors. For the signed estimate we keep the full covariance matrix of the rim predictions. Its Frobenius norm can be controlled by a single signed sum because a coupling at an opposite contact cancels out of the two-replica Boltzmann numerator. Differentiation or sign reversal still acts on the partition function in the denominator. The same calculation gives a one-copy variance test without any path requirement in Section~\ref{sec:block}.

Section~\ref{sec:deletion} explains a difficulty in estimating contact counts by prescribing the entire set of contacts between two clusters. For uniform signs and $\tanh\beta>2^{-1/9}$, a sum of comparison weights based on separate bond deletions grows exponentially in $r^2$. The family responsible for this lower bound has exponentially small probability in the original model.

\section{From a contact to a bond prediction}\label{sec:prediction}

Let $U_A$ denote the restriction of $\sigma$ to the rim of $Q_A$, and let $U'_A$ be the corresponding restriction of $\tau$. For the core bonds form the centered vector and its covariance
\[
 g_A(U_A)=\av{X_{I_A}(\sigma)\mid U_A}-m_{I_A},
 \qquad G_A=\av{g_A(U_A)g_A(U_A)^\top}.
\]
The conditioning is at fixed disorder. Write $C=\Cov_{\mu_J}(X)$ and use $C_I$ for its principal submatrix on $I$. The symbol $\preceq$ denotes positive semidefinite order.

\begin{lemma}\label{lem:project}
For $I=I_A$, let $D=(X_I(\sigma)-X_I(\tau))/2$ and $\Gamma_A=\av{vv^\top}$. Then
\begin{equation}\label{eq:sandwich}
 \av{2v\mid U_A}=g_A(U_A),\qquad
 \tfrac12 G_A\preceq\Gamma_A\preceq\tfrac12 C_I .
\end{equation}
\end{lemma}

\begin{proof}
Condition on the overlap field $q$ in $Q_A$, the blue graph there and $U_A$. The second rim is then known. Given $q$, an internal edge with unlike labels has two-copy weight one. For equal labels its weight expands as
\[
 e^{2\beta J_f X_f(\sigma)}
 =e^{-2\beta|J_f|}
  +(e^{2\beta|J_f|}-e^{-2\beta|J_f|})
       \mathbf 1_{\{J_f X_f(\sigma)>0\}},
\]
where the second term corresponds to a blue bond. Exterior interactions can affect this expansion only through the two rims. The orientation of $\sigma$ on each blue component is fixed up to a common sign. If the component misses the rim, reversing both replicas on it preserves the weight and all observations.

At equal endpoint labels $D_e=0$. At opposite labels $D_e=X_e(\sigma)$. If either endpoint component then misses the rim, its reversal negates $D_e$. If both reach the rim, the value of $D_e$ is determined by the observations. Thus the conditional expectation of $D$ is $v$. Conditioning further down to just the two rims gives $(g_A(U_A)-g_A(U'_A))/2$. The two copies are independent before conditioning, giving the first identity after averaging $U'_A$. Successive conditional expectations decrease second moments in positive semidefinite order, and the initial and final second moment matrices are $C_I/2$ and $G_A/2$.
\end{proof}

\section{Cut observables at several scales}\label{sec:cuts}

We give the common part of the two tests. Constants $K$ are absolute and may change from line to line. Subscripts indicate allowed dependence. Use the separating-cut estimate \cite[Lemma~2]{Rim}. For sites $a,b$, set $F=\sigma_a\sigma_b$ and $u_e=\Cov_{\mu_J}(F,X_e)$. For the edge boundary $S$ of any deterministic vertex set containing $a$ but not $b$,
\begin{equation}\label{eq:cut}
 \E|\av{F}|\le A_\beta\,\E\norm{u_S},
 \qquad
 A_\beta=\begin{cases}
 \beta\sqrt{\pi/2} & \text{for Gaussians},\\
 \pi(e^{4\beta}-1)/8 & \text{for uniform signs}.
 \end{cases}
\end{equation}
Indeed reversing the couplings on this cut negates the correlation. The estimate uses a Gaussian rotation or the $L^1$ inequality on the discrete cube followed by one-bond reweighting. All vector norms are Euclidean.

Take a finite nonempty set $\mathcal D$ of nonnegative integers, let $M=\max\mathcal D$ and put $s_j=16r_j$. Call an ordered pair $(a,b)$ good if $a$ is at distance at least $4s_M$ from the boundary and $b$ at distance greater than $4s_M$ from $a$. Distances are in the sup norm. The fraction of other pairs is at most $Ks_M/L$, by counting the boundary strip and the box about $a$. Write
\[
 [Z]=V^{-2}\sum_{(a,b)\ {\rm good}}\E Z .
\]
For a good pair let $S_k$ be the edges between radii $k-1$ and $k$ about $a$. For $s_i\le k<2s_i$ and $i\in\mathcal D$, put
\[
 \lambda_{i,S_k}=\frac{u_{S_k}}{s_i\norm{u_{S_k}}}
 \quad\text{with value zero if the denominator vanishes}.
\]
These vectors, fixed in thermal averages, are supported on $B_i=\bigcup_{s_i\le k<2s_i}S_k$ with $\norm{\lambda_i}^2\le 1/s_i$. For $i\le j$ define
\[
 W_i=\sum_{e\in B_i}\lambda_{i,e}(X_e-m_e),\qquad
 W_{ij}=\sum_{A\text{ at }r_j}\ \sum_{e\in B_i\cap I_A}
       \lambda_{i,e}\,g_{A,e}(U_A),\qquad Y_i=W_{ii}.
\]
Every required box is retained, since each of its sites is within $2r_j$ of any core tail. At scale $i$ the contributing boxes lie outside radius $3s_i/4$ about $a$, since $s_i-1-2r_i\ge3s_i/4$. They also miss $b$. By the Gibbs property the expectation of a bond product against any observable exterior to the strict interior of its box is preserved by projection on the rim. Apply this separately to each edge, then average \eqref{eq:cut} over the radii:
\begin{equation}\label{eq:signal}
 [|\av{F}|]\le A_\beta[\av{FW_i}]= A_\beta[\av{FY_i}].
\end{equation}

For $i<j$ of the same parity, $s_i\le s_j/4$. All boxes used in $Y_i$ or $W_{ij}$ lie within radius $2s_i+2r_j\le5s_j/8$ of $a$. If $T$ depends only on spins at radii at least $3s_j/4$, then
\begin{equation}\label{eq:reproject}
 \av{TY_i}=\av{TW_i}=\av{TW_{ij}} .
\end{equation}
This is the same termwise projection, now at two scales. The larger boxes may contain $a$. Only the support of $T$ matters.

\section{Truncation on nested exteriors}\label{sec:trunc}

For each tile take any integrable random vector $H_A$ on $I_A$ with
$\av{H_A\mid U_A}=g_A(U_A)$. Extra randomness is allowed. Split $H_A=H_A^{(1)}+H_A^{(2)}$ in any way, and put
\[
 h_j=1+\mathcal M_{r_j,L}\big(\norm{H_A^{(1)}}^2/r_j\big),
 \qquad
 \epsilon_j=\mathcal M_{r_j,L}\big(\norm{H_A^{(2)}}/\sqrt{r_j}\big).
\]
The first part will pay a second moment. For the second part we will use only its first absolute moment.

\begin{proposition}\label{prop:trunc}
For finite $h_j$ on $\mathcal D$,
\begin{equation}\label{eq:trunc}
 P_L\le K\frac{s_M}{L}
   +K_\beta\left(\max_{j\in\mathcal D}\epsilon_j+
     \left(\sum_{j\in\mathcal D}h_j^{-1}\right)^{-1/2}\right).
\end{equation}
\end{proposition}

\begin{proof}
First work with any nonempty subset $\mathcal D'$ of one parity. We choose it at the end. At fixed $J,a,b$, let $\mathcal F_j$ be generated by spins at distances at least $3s_j/4$ from $a$. The conditional expectations $F_j=\av{F\mid\mathcal F_j}$ are taken on decreasing fields of events. For consecutive indices in $\mathcal D'$ take $\Delta_j=F_j-F_{\rm next}$, using $\av F$ as the successor at the last index. Orthogonality and boundedness give
\[
 |\Delta_j|\le 2,\qquad
 a_j^2=[\av{\Delta_j^2}],\qquad
 \sum_{j\in\mathcal D'} a_j^2\le1 .
\]
Since $Y_i$ is $\mathcal F_i$-measurable, first replace $F$ by $F_i$ against $Y_i$. Expand $F_i-\av F$ in differences and use \eqref{eq:reproject} only for $j>i$. This gives
\begin{equation}\label{eq:mart}
 \av{FY_i}=\sum_{\substack{j\in\mathcal D'\\j\ge i}}\av{\Delta_j W_{ij}},
\end{equation}
where the diagonal uses $Y_i=W_{ii}$.

Split $W_{ij}$ into $W_{ij}^{(l)}$ using $\av{H_A^{(l)}\mid U_A}$ in place of $g_A$. By Cauchy--Schwarz over edges and conditional Jensen,
\[
 [\av{(W_{ij}^{(1)})^2}]
 \le K\frac{s_i}{V}\sum_{A\text{ at }r_j}\E\av{\norm{H_A^{(1)}}^2}
 \le K 2^{i-j} h_j .
\]
In fact an edge can be in $B_i$ for at most $K s_i^2$ centers $a$, while the squared coefficient norm costs $1/s_i$ and summing over $b$ costs at most $V$. Apply Cauchy--Schwarz against $\Delta_j$.

For the second part, fix a tile at $r_j$ and a vector $z$ on its bonds. Writing $B_i(a)$ to specify the center, we have
\[
 \sum_a\norm{z_{I_A\cap B_i(a)}}\le K r_j s_i\norm z.
\]
At most $K r_j^2$ centers can meet the tile and every edge occurs at most $K s_i^2$ times. The inequality follows by Cauchy--Schwarz in the center. Use the triangle inequality over tiles, the bound $|\Delta_j|\le2$ and conditional Jensen for the norm to obtain
\[
 [\av{|\Delta_j W_{ij}^{(2)}|}]
 \le K\frac{r_j\sqrt{s_i}}{V}\sum_{A\text{ at }r_j}\E\av{\norm{H_A^{(2)}}}
 \le K 2^{(i-j)/2}\epsilon_j .
\]
This estimate allows the choice of the exceptional part to depend on the sampled spins. Together with \eqref{eq:signal} and \eqref{eq:mart}, it gives
\begin{equation}\label{eq:tri}
 [|\av F|]\le K_\beta\sum_{\substack{j\in\mathcal D'\\ j\ge i}}
  2^{(i-j)/2}(a_j\sqrt{h_j}+\epsilon_j).
\end{equation}

Choose the parity with at least half of the reciprocal sum in \eqref{eq:trunc}. Keep its first index. After keeping $i$, discard indices until the first $j$ with $h_j\le2^{(j-i)/2}h_i$, keep that $j$, and repeat. The discarded reciprocal mass after $i$ is at most $K/h_i$ by a geometric sum. Thus for the set $\mathcal D'$ retained,
\[
 Z=\sum_{i\in\mathcal D'}h_i^{-1}\ge K^{-1}\sum_{i\in\mathcal D}h_i^{-1}.
\]
The growth inequality holds for any two retained indices $i\le j$ by multiplication. Average \eqref{eq:tri} with weights $1/(Zh_i)$. The contribution of the $\epsilon_j$ is at most $K_\beta\max\epsilon_j$. For the rest,
\[
 2^{(i-j)/2}\frac{\sqrt{h_j}}{h_i}\le 2^{(i-j)/4}h_i^{-1/2}.
\]
At fixed gap $j-i$, the sum of $a_j h_i^{-1/2}$ over the corresponding pairs is at most $\sqrt Z$ by Cauchy--Schwarz. Sum over gaps and include the excluded site pairs to get \eqref{eq:trunc}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unsigned}]
Take $H_A=2v$ using Lemma~\ref{lem:project}. Set $Y=\norm{H_A}/\sqrt{r_j}=2\sqrt{N_A/r_j}$ and truncate radially at length $K_j\sqrt{r_j}$, leaving the excess in $H_A^{(2)}$. Then
\[
 h_j=1+\mathcal M_{r_j,L}\big(\min(Y,K_j)^2\big),\qquad
 \epsilon_j=\mathcal M_{r_j,L}\big((Y-K_j)_+\big).
\]
Put $p=2\alpha$ and $B_j=2^p b_j$. For $0<\eta<1$ take $K_j=(B_j/\eta)^{1/(p-1)}$. Since $(Y-K_j)_+\le Y^p/K_j^{p-1}$ and $\min(Y,K_j)^2\le Y^p K_j^{2-p}$,
\[
 \limsup_L \epsilon_j\le\eta,\qquad
 \limsup_L h_j\le 1+\eta^{-(2-p)/(p-1)}B_j^{1/(p-1)}.
\]
Apply \eqref{eq:trunc} on a fixed finite set and let $L\to\infty$ first. By \eqref{eq:unsigned} the resulting reciprocal sum can be made arbitrarily large by enlarging the set. Finally let $\eta\downarrow0$.
\end{proof}

The same proof with a common cutoff gives the following endpoint condition. It suffices that some infinite set $\mathcal J$ satisfy
\begin{equation}\label{eq:ui}
 \lim_{K\to\infty}\sup_{j\in\mathcal J}\limsup_{L\to\infty}
 \mathcal M_{r_j,L}\big((\sqrt{N_A/r_j}-K)_+\big)=0 .
\end{equation}
Indeed at any fixed cutoff the $h_j$ are uniformly bounded. The proof does not give this conclusion from bounded first moments of the square roots alone.

\section{The signed sum}\label{sec:signed}

\subsection{Keeping the full matrix}
Write $\norm{\cdot}_{\HS}$ for the Frobenius norm. With the same cuts as in Section~\ref{sec:cuts}, change the scale cost to
\[
 h_j=1+\frac{r_j}{V}\sum_{A\text{ at }r_j}\E\norm{G_A}_{\HS}.
\]
In contrast to a trace bound, this cost can be small when the predicted variations are spread over many directions.

\begin{proposition}\label{prop:matrix}
For any finite nonempty set $\mathcal D$ of scales as in Section~\ref{sec:cuts},
\[
 P_L^2\le K\frac{s_M}{L}+K_\beta\left(\sum_{j\in\mathcal D}h_j^{-1}\right)^{-1}.
\]
\end{proposition}

\begin{proof}
Keep the parity contributing at least half the reciprocal sum, calling the retained set $\mathcal D'$. For $i<j$ in this set, apply \eqref{eq:reproject} with $T=Y_j$. This gives
\[
 \av{Y_iY_j}=\av{W_{ij}Y_j}.
\]
The displayed equality also holds on the diagonal by $Y_i=W_{ii}$ alone.

For two tiles at $r_j$ put $K_{AB}=\av{g_A g_B^\top}$. Then
\begin{equation}\label{eq:cross}
 \norm{K_{AB}}_{\HS}^2\le \norm{G_A}_{\HS}\norm{G_B}_{\HS}.
\end{equation}
Indeed use two independent draws of the entire spin configuration at fixed $J$, with primes denoting the second draw. The left side is $\av{(g_A^\top g'_A)(g_B^\top g'_B)}$. Apply Cauchy--Schwarz. This allows overlapping boxes.

For fixed $A,B$, let $K_{AB}(a)$ be the restriction to rows in $B_i(a)\cap I_A$ and columns in $B_j(a)\cap I_B$. As in the center count of Section~\ref{sec:trunc},
\[
 \sum_a\norm{K_{AB}(a)}_{\HS}\le K r_j s_i \norm{K_{AB}}_{\HS}.
\]
There are at most $K r_j^2$ possible centers, and each entry occurs for at most $K s_i^2$ centers by its first edge. For each $A$ only a bounded number of $B$ can contribute, and conversely, since the tails are within $4s_j$ of one another and $s_j=16r_j$.

In $\av{W_{ij}Y_j}$ bound the bilinear form for this tile pair by $\norm{K_{AB}(a)}_{\HS}/\sqrt{s_i s_j}$ using the two coefficient norms. Sum over $b$ at cost at most $V$. The center bound, \eqref{eq:cross} and the arithmetic-geometric mean inequality give
\[
 [|\av{Y_iY_j}|]\le K\sqrt{\frac{s_i}{s_j}}\,\frac{r_j}{V}
      \sum_{A\text{ at }r_j}\E\norm{G_A}_{\HS}
 \le K 2^{(i-j)/2}h_j .
\]
Put $Z=\sum_{i\in\mathcal D'}h_i^{-1}$ and $p_i=1/(Zh_i)$. Average \eqref{eq:signal} and apply Cauchy--Schwarz, using $F^2=1$:
\[
 [|\av F|]^2\le A_\beta^2\left[\left\langle
   \Big(\sum_{i\in\mathcal D'}p_iY_i\Big)^2\right\rangle\right]
 \le K_\beta\sum_{i\le j}p_i p_j 2^{(i-j)/2}h_j
 \le K_\beta/Z .
\]
The sums here use the retained indices. The last step uses $p_jh_j=1/Z$ and a geometric series. Restore the omitted pairs, whose fraction and hence squared fraction are at most $K s_M/L$.
\end{proof}

\subsection{A scalar comparison}

Let $I$ be deterministic. Consider a bounded random vector $v$ indexed by $I$, formed from the two replicas, the disorder and independent auxiliary uniforms. Impose the following two conditions at fixed spin pair and fixed uniforms.
\begin{enumerate}
\item $v_e=0$ unless the endpoint labels $q$ differ across $e$.
\item On every edge of $I$ with different endpoint labels, varying its coupling leaves the entire vector unchanged.
\end{enumerate}
These hold for the contact vector, since an edge of changing label can never be blue. They also hold for the unrestricted half difference $D$ on $I$. Only the two stated properties of $v$ are needed in the next proposition.

\begin{proposition}\label{prop:scalar}
For $w$ from \eqref{eq:weights} and $S=w_I^\top v$,
\begin{equation}\label{eq:scalar}
 \E\av{v^\top C_I v}\le
 \begin{cases}
  2\E\av{S^2}+(2\beta^2)^{-1}\E\av{\norm v^2}
      &\text{for Gaussians},\\[2pt]
  \tfrac14\E\av{S^2} &\text{for uniform signs}.
 \end{cases}
\end{equation}
\end{proposition}

\begin{proof}
Put $H=J_I^\top v$ and $T=m_I^\top v$. Freeze the pair and uniforms in each term of the expectation, retaining the pair's probability as a function of $J$. On an edge of different labels, $X_e(\sigma)+X_e(\tau)=0$. Consequently only the normalizing factor $Z_J^{-2}$ of this probability depends on $J_e$.

For Gaussians, the derivative of the pair probability in this coordinate is $-2\beta m_e$ times itself. Integrate by parts in $J_e$ in each summand with factor $J_e v_e$ in $H$. Using $\partial_e m_f=\beta C_{ef}$ gives
\begin{align*}
 \E\av{H^2}&=\E\av{\norm v^2}-2\beta\E\av{HT},\\
 \E\av{HT}&=\beta\E\av{v^\top C_I v}-2\beta\E\av{T^2}.
\end{align*}
Equal-label terms vanish identically. In the other terms no derivative of a bond activation is required, and bounded spins, bounded $v$ and Gaussian tails justify the integrations. Eliminate $\E\av{HT}$ and use $\E\av{H^2}\ge0$ and $S=T$.

For uniform signs, put $\kappa=\sinh(2\beta)$ and $c=\cosh(2\beta)$. Superscript $e$ means evaluation at $J^e$ with the pair and uniforms still fixed. One-copy reweighting by $(c-\kappa J_e X_e)/\rho_e$ gives
\[
 m_f-m_f^e=\kappa J_e C_{ef}/\rho_e .
\]
For related local sign reweighting identities see \cite[Sections~2--3]{OO}. In a term with $v_e\ne0$, the pair probability at reversed disorder is $\rho_e^{-2}$ times its original value. Moreover $\rho_e^e=1/\rho_e$, $v^e=v$, and the prior on signs is invariant. Hence
\begin{align*}
 \E\av{v^\top C_I v}
  &=\kappa^{-1}\E\left\langle\sum_{e\in I} v_e J_e\rho_e(T-T^e)\right\rangle\\
  &=\kappa^{-1}\E\left\langle T\sum_{e\in I}v_e J_e(\rho_e+\rho_e^{-3})\right\rangle\\
  &=\E\av{T(S-T)}\le\tfrac14\E\av{S^2}.
\end{align*}
The second line reverses $J_e$ only in the term with $T^e$. Two inverse powers come from the replica probability and one from $\rho_e^e$. The third line uses $J_e\rho_e=cJ_e-\kappa m_e$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:signed}]
Apply Lemma~\ref{lem:project} on $I=I_A$. Since the trace of a product of two positive semidefinite matrices is nonnegative, the two comparisons there imply
\[
 \norm{G_A}_{\HS}^2\le 4\tr(\Gamma_A^2)
 \le 2\tr(C_I\Gamma_A)=2\av{v^\top C_I v}.
\]
For the first inequality take the trace of the product of $2\Gamma_A-G_A$ and $2\Gamma_A+G_A$. By Proposition~\ref{prop:scalar} and $\norm v^2\le 2r_j^2$,
\[
 h_j\le 1+\left(\frac1V\sum_{A\text{ at }r_j}\E\norm{G_A}_{\HS}^2\right)^{1/2}
 \le K_\beta\left(1+\sqrt{\mathcal M_{r_j,L}\big((S_A/r_j)^2\big)}\right).
\]
Here Cauchy--Schwarz uses at most $V/r_j^2$ tiles. In Proposition~\ref{prop:matrix} take the volume limit superior on each fixed finite set of scales, using $\limsup_L h_j\le K_\beta d_j$. Now increase the set and use \eqref{eq:signed}.
\end{proof}

\section{A single-copy variance test}\label{sec:block}

For a deterministic set $I$ put
\[
 V_I(J)=\Var_{\mu_J}\Big(\sum_{e\in I}w_e X_e\Big)=w_I^\top C_Iw_I .
\]
The weights are held fixed in the variance. For the unrestricted $v=D$ we have $\av{vv^\top}=C_I/2$. Thus \eqref{eq:scalar} gives
\begin{equation}\label{eq:block}
 \E\norm{C_I}_{\HS}^2\le
 \begin{cases}
  2\E V_I(J)+|I|/(2\beta^2)&\text{for Gaussians},\\
  \tfrac14\E V_I(J)&\text{for uniform signs}.
 \end{cases}
\end{equation}
For Gaussians this is the bond version of the thermal energy variance calculation of Guerra \cite[Theorem~2, Eq.~(21)]{Guerra}. Indeed retaining the discarded term gives
\[
 \E J_I^\top C_I J_I=\E\tr C_I-2\beta^2\E\big(\tr(C_I^2)-2m_I^\top C_I m_I\big).
\]
The contact comparison above applies the calculation with the additional path restriction.

\begin{corollary}\label{cor:block}
Tile at integer side $s$, now keeping every tile meeting $\Lambda_L$. Let $I(A)$ consist of all edges of the full graph whose tails are in the concentric $3s$ square, with no condition on their heads. If along some sequence of integers $s\to\infty$,
\[
 \limsup_{L\to\infty}\frac1V\sum_A\E V_{I(A)}(J)=O((\log s)^3),
\]
then $P_L\to0$.
\end{corollary}

\begin{proof}
Every ordered pair of edges whose tails are within sup distance $s$ belongs to at least one common set $I(A)$, by using the tile containing the first tail. Every edge occurs in at most nine such sets. Write $\delta(e,f)$ for minimum sup distance between endpoints. If $\delta(e,f)\le s-2$, their tails are within $s$. Thus \eqref{eq:block} gives
\[
 \E\left(\frac1V\sum_{\delta(e,f)\le s-2} C_{ef}^2\right)
 \le K_\beta\left(1+\frac1V\sum_A\E V_{I(A)}(J)\right).
\]
By Jensen the expectation of the square root on the left is $O((\log s)^{3/2})$ after the volume limit superior along this sequence. This is the sufficient condition of \cite[Theorem~6]{Site} at cutoffs $s-2$.
\end{proof}

\section{What is lost by deleting contacts separately}\label{sec:deletion}

In this section use uniform signs and fix one retained tile with $Q=Q_A$. Contract each blue component inside $Q$ to a vertex. Keep the vertices for components meeting the rim, and at most one edge for each pair of them that are neighbors. The resulting simple planar graph has at most three times as many edges as rim sites. Thus the difficulty in bounding $N_A$ is the number of contacts of a \emph{single pair} of components.

For a nonempty $S\subseteq E(Q)$ let $G_S$ be the event that two rim-touching blue components of opposite overlap signs have exactly $S$ as the set of all edges joining them in $Q$. These edges include contacts outside the core. The pair is determined by any edge of $S$ on this event. Testing $G_S$ with all edges of $S$ forced closed gives the same indicator, since different labels across each edge of $S$ are required.

\subsection{One prescribed set}
Fix the disorder off $S$. Use subscript zero for the Gibbs law on the full square with the interactions on $S$ removed, and $\E_S$ for averaging the $n=|S|$ remaining signs. Define
\[
 p(u)=\mu_0(X_S=u),\qquad
 a_S=\sum_u\sqrt{p(u)p(-u)},\qquad
 M(J_S)=Z_J/Z_0=\sum_u p(u)e^{\beta J_S\cdot u}.
\]
We have $0<a_S\le1$ since a checkerboard spin flip negates all edge products and the law has full support. Write $\Prob_J$ and $\Prob_0$ for the respective two-copy probabilities including blue sampling. Then
\begin{equation}\label{eq:delete}
 \E_S\Prob_J(G_S)=\Prob_0(G_S)\,\E_S M(J_S)^{-2}
 \le \frac{K_\beta}{\sqrt n}\frac{\Prob_0(G_S)}{a_S^2}.
\end{equation}
For the identity the exponent on $S$ cancels in the two-copy numerator and the test has no further dependence on $J_S$. The inverse square comes from both normalizations, as in the cavity comparison of \cite[Lemma~3.2]{Blue}.

For the bound, on the support put
\[
 \nu(u)=a_S^{-1}\sqrt{p(u)p(-u)},\qquad h(u)=\tfrac12\log(p(u)/p(-u)).
\]
Pairing $u$ with $-u$ gives $M(J_S)=a_S\sum_u\nu(u)\cosh(\beta J_S\cdot u+h(u))$. Apply Jensen to the inverse square. For each $u$, $J_S\cdot u$ has the law of a sum of $n$ fair signs. Its largest atom is at most $K/\sqrt n$, by the central binomial bound, and
$\sup_h\sum_{k\in\mathbb Z}\cosh^{-2}(\beta k+h)<\infty$
by summing the exponential tails. This proves \eqref{eq:delete} without discarding the shifts.

Take $k_r=\log(2r)\log(2+\log(2r))$. Pairs with at most $k_r$ contacts contribute at most $K r k_r$ deterministically, by the planar count. For the rest count all their contacts and apply \eqref{eq:delete}. We obtain
\begin{equation}\label{eq:mass}
 \E\av{N_A}\le K r k_r+K_\beta D_r(Q),\qquad
 D_r(Q)=\sum_{\substack{S\subseteq E(Q)\\ |S|> k_r}}
 \sqrt{|S|}\,\E_{S^c}\frac{\Prob_0(G_S)}{a_S^2},
\end{equation}
where $\E_{S^c}$ averages all disorder off $S$. Each summand uses a different deleted law. If the spatial average of $D_r(Q)$ were $O(rk_r)$ after the volume limit superior, Proposition~\ref{prop:trunc} with $H_A^{(1)}=2v$ and $H_A^{(2)}=0$ would suffice, since $\sum_{j\ge1}1/k_{2^j}=\infty$.

\subsection{An exponential loss}

\begin{proposition}\label{prop:loss}
If $\tanh\beta>2^{-1/9}$, then $D_r(Q)\ge\exp(c_\beta r^2)$ for all large $r$, uniformly over embedded squares, for some $c_\beta>0$. The sets used for this lower bound have union probability at most $\exp(-c'_\beta r^2)$ in the original model at every fixed finite $\beta>0$, uniformly in the signs.
\end{proposition}

\begin{proof}
Put $\ell=3r$ and $m=\ell-1$. The centers of unit faces form an $m$ by $m$ grid. Add separate terminal vertices at the midpoints of perimeter edges, with a segment to the adjacent face center. Consider a simple dual path from a top terminal to a bottom terminal visiting every center. Take $S$ to be the primal edges crossed, including the two terminal edges, so $|S|=m^2+1$.

We give a count for these dimensions, using elementary Hamiltonian traversals as in \cite[Section~9, Table~6]{BGJ}. There are $r-1$ strips of three rows followed by two final rows. Traverse successive three-row strips in alternating horizontal directions, entering at the near top corner and leaving at the far bottom corner. In each such strip take $r-1$ blocks of three columns, then two columns. In each $3$ by $3$ block go from the entering corner to the diagonally opposite one by a row snake or a column snake. Link successive blocks by one horizontal step. In the two remaining columns, if entering at the bottom, go up the near column and down the far one. If entering at the top, snake across the three rows. Either choice of entrance ends at the far bottom corner. Step down to the next strip. Snake along the final two rows and attach the two terminals. Each of the $(r-1)^2$ block choices changes the edge set independently. This gives at least $2^{(r-1)^2}$ distinct sets $S$.

The arc separates $Q$ into two sides. Every crossed edge joins opposite sides. The remaining primal graph has no cycle, since a simple cycle would enclose a face center that the path could not visit from its terminal. There are $2\ell(\ell-1)-(m^2+1)=\ell^2-2$ remaining edges. Consequently the graph consists of exactly two trees, one on each side, both meeting the rim at the ends of a crossed perimeter edge. Their full mutual contact set is $S$. In fact at least $(r-1)^2$ of the contacts are in the core, since each face wholly in the core has two crossed edges and each edge borders at most two faces.

First use the deleted free law on $Q$ alone. A tree spin configuration is determined by one root spin and its edge products. The root is fair and the products are independent, each satisfying its bond with probability $(1+e^{-2\beta})^{-1}$. This is also the tree calculation obtained by iterating leaf removal, cf.\ \cite[Section~2.1]{Blue}. Require both copies to satisfy every remaining edge, all these edges to open, and the two trees to have opposite overlap labels. This implies $G_S$ and costs probability
\[
 \tfrac12\left(\frac{1-e^{-4\beta}}{(1+e^{-2\beta})^2}\right)^{\ell^2-2}
 =\tfrac12(\tanh\beta)^{\ell^2-2}.
\]
In the full deleted model, condition on spins outside $Q$. The $b\le4\ell$ interactions across its boundary change the one-copy density relative to this free law by a factor at least $e^{-2\beta b}$, including normalization. Pay this factor twice and use $a_S\le1$. For large $r$ we obtain
\[
 D_r(Q)\ge \tfrac12\sqrt{m^2+1}\,2^{(r-1)^2}
                    e^{-48\beta r}(\tanh\beta)^{9r^2-2}.
\]
The coefficient of $r^2$ in the logarithm is $\log 2+9\log\tanh\beta$, positive under the stated condition.

In the original experiment, any such $G_S$ requires a change of $q$ on every unit face. Choose at least $c r^2$ vertex-disjoint faces. Given $\sigma$ and all spins of $\tau$ off one such face, the probability of matching $\sigma$ on the face is at least $(1+e^{8\beta})^{-4}$. Reveal the four spins in turn and use the single-spin lower bound, which survives averaging unrevealed spins. A match precludes a change there. Conditioning successively for disjoint faces bounds the entire union by $(1-(1+e^{8\beta})^{-4})^{c r^2}$.
\end{proof}

Thus the prescribed-set gain in \eqref{eq:delete} does not control the cost of summing over sets at low temperature. The next argument compares configurations in the original experiment and keeps the activation rule fixed.

\section{Predicting the contact set}\label{sec:entropy}

We now prove \eqref{eq:introentropy}. Abbreviate $Q=Q_A$, $\mathcal C=\mathcal C_A$ and $n=|\mathcal C|$. Write $\mathbf E$ for the joint expectation. The observation $Y_\tau$ is obtained from $Y_\sigma$ by exchanging the two replicas throughout, including their order outside $A$. For each observation $y$ let $\pi(\cdot\mid y)$ assign nonnegative masses of total at most one to subsets of the internal edges of $A$, measurably in $y$. Use the same rule for both replicas and put
\[
 \ell_\sigma=-\log\pi(\mathcal C\mid Y_\sigma),\qquad
 \ell_\tau=-\log\pi(\mathcal C\mid Y_\tau),
\]
allowing infinite lengths for zero masses.

\begin{theorem}[Contact prediction]\label{thm:prediction}
There are $c_\beta>0$ and $K_\beta<\infty$ such that for every such rule,
\begin{equation}\label{eq:length}
 \mathbf E\exp\bigl(c_\beta n-(\ell_\sigma+\ell_\tau)/4\bigr)\le \exp(K_\beta r).
\end{equation}
In particular \eqref{eq:introentropy} holds. If $r_j=2^j$ and
\[
 a_j=1+\limsup_{L\to\infty}\frac{r_j}{V}\sum_A H(\mathcal C_A\mid Y_{\sigma,A}),
 \qquad \sum_{j\ge1} a_j^{-1}=\infty,
\]
where the sum over $A$ uses the retained tiles at side $r_j$, then $P_L\to0$.
\end{theorem}

The exponential estimate uses both descriptions. For the entropy bound we use the true conditional distribution for $\pi$. The two lengths then have the same mean $H(\mathcal C\mid Y_\sigma)$. Jensen's inequality and $N_A\le n+2r$ give \eqref{eq:introentropy}. To obtain the site conclusion, use Lemma~\ref{lem:project} and Proposition~\ref{prop:trunc} with $H_A^{(1)}=2v$ and $H_A^{(2)}=0$. Since $\norm{v}^2=N_A$, we have
\[
 \limsup_{L\to\infty} h_j
 =1+\limsup_{L\to\infty}\frac{4r_j}{V}\sum_A\mathbf E N_A
 \le K_\beta a_j.
\]
Take the volume limit superior in \eqref{eq:trunc} on a fixed finite interval of scales, then enlarge the interval. This gives the assertion, including the rate in the introduction since $a_j=O(j\log(2+j))$ suffices.

\subsection{A comparison inside a free square}

Call an internal contact good if neither endpoint is on the inner vertex boundary $\partial A$ and all bonds incident to either endpoint have magnitude in $[1/2,2]$. Let $G$ count good contacts. First fix nonzero couplings in $A$, take two independent free samples there and mark an arbitrary subset $M\subseteq\partial A$. For this auxiliary experiment let $W$ be the set of vertices reaching $M$ by internal blue paths. Use the definitions of $\mathcal C$ and $G$ with this $W$.

Condition on a possible $W$. Write $a(u,v)$ for the conditional probability that the two configurations on $W$ are $u,v$. Let $R(u,v)$ be the probability under independent activations within $W$ that every vertex of $W$ reaches $M$ there, with spins $u,v$. We claim that
\begin{equation}\label{eq:diag}
 a(u,v)\le e^{-\delta G/2}\sqrt{a(u,u)a(v,v)}
\end{equation}
for some $\delta>0$ depending only on $\beta$. Here $G$ is evaluated at $u,v$.

On the support, the mass is proportional to $R(u,v)$ times the two Boltzmann factors on $W$ and a contribution from $A\setminus W$. Every edge $xy$ leaving $W$ must be closed. Combining that probability with its Boltzmann factors gives $e^{-2\beta|J_{xy}|}$ when $q_x=q_y$ and $1$ otherwise. Up to constants the outside contribution is therefore the free two-copy expectation on $A\setminus W$ of
\[
 \prod_{x\in W,\,y\in A\setminus W:\,x\sim y}
 \bigl(1-\tanh(\beta|J_{xy}|)\,u_xv_x\sigma_y\tau_y\bigr).
\]
In the expansion odd terms vanish by spin flip. Even terms have nonnegative coefficients in the variables $u_xv_x$ because the two spin moments multiply to a square. The outside contribution is thus largest when $u=v$. The internal Boltzmann factors at $u,v$ are the geometric mean of those at $u,u$ and $v,v$.

It remains to estimate the activation probabilities. Separate $W$ according to $uv=+1$ or $-1$. Under $u,v$ the two classes must each reach their own markers. In passing to $u,u$ retain this requirement in the minus class. Add the good contacts satisfied by $u$, one at a time. Their minus endpoints already reach markers, so in the plus class these are independent potential edges to a root.

For an addition at $x$ in the plus class, expose the current graph except for edges incident to $x$, including any earlier root edges at $x$ among the unexposed ones. Temporarily remove $x$. A component is rooted if it contains a marker or the root. Each unrooted component must connect to $x$, and $x$ must connect to at least one rooted component. These requirements use disjoint edge sets. Only the last probability changes. If $w$ was the probability of no direct rooted connection, the gain in success probability for this requirement is $p_e w$, where $p_e$ is the new opening probability. At most three old edges at $x$ can lead to rooted components. Hence $w\ge e^{-24\beta}$ and $p_e\ge1-e^{-2\beta}$. The multiplicative gain is at least
\[
 e^\delta=1+(1-e^{-2\beta})e^{-24\beta}
\]
when the old probability is positive, and the multiplicative inequality holds also when it is zero. Average over the exposure and iterate. Additional eligible edges can only help. The same estimate applies to $v,v$. Every good contact is satisfied by exactly one of $u,v$, so $R(u,u)R(v,v)\ge e^{\delta G}R(u,v)^2$. This proves \eqref{eq:diag}.

For fixed $W$ allow arbitrary, possibly different, prediction rules for $\mathcal C$ given $u$ and given $v$, with lengths $l_u,l_v$. Every connected component of the graph induced by $W$ contains a marker. The set $\mathcal C$ specifies the products of the labels $uv$ along all its edges. Given $u$, at most $2^{|M|}$ choices of $v$ produce the same $\mathcal C$, and conversely. Applying \eqref{eq:diag} and Cauchy--Schwarz gives
\begin{align}
 \mathbf E_{\rm free}\bigl[e^{\delta G/2-(l_u+l_v)/2}\mid W\bigr]
 &\le \sum_{u,v}\sqrt{a(u,u)e^{-l_u}a(v,v)e^{-l_v}}\notag\\
 &\le 2^{|M|}\sum_u a(u,u)\le 2^{|M|}.
 \label{eq:mark}
\end{align}

\subsection{The actual exterior observation}

Return to the full volume. Condition on $J$, the exterior spins and the blue indicators with both endpoints outside $A$. Leave the crossing indicators unobserved for now. Comparing each copy's numerator and normalization with the free ones bounds the pair mass inside $A$ by its free counterpart times
\[
 \exp\left(4\beta\sum_{e\text{ leaving }A}|J_e|\right).
\]
The internal activation rule is unchanged. Sum over at most $2^{4r}$ crossing patterns, bounding their probabilities by one. Also sum over at most $2^{4r}$ choices of $M=T\cap\partial A$.

For each consistent choice, $W=T\cap A$ is precisely the set reaching $M$ internally. Indeed a path from $A$ to the rim first meets $\partial A$ at a vertex of $M$. The exterior part of $T$ is also determined. Take the exterior blue components that hit the rim or have a crossing blue edge to $M$, as seen by following a path from the rim up to its last exit from $A$. Thus for fixed exterior data, crossing pattern, $M$ and $W$, the two rules reduce to rules of the form in \eqref{eq:mark}. They can be extended by zero on impossible observations. Dropping consistency restrictions increases the bound on the nonnegative sum. Apply \eqref{eq:mark}, average over $W$ in the free experiment and use $|M|\le4r$. The boundary factor has expectation at most exponential in $r$ by independence and the finite exponential moments of $|J_e|$. We have proved
\begin{equation}\label{eq:good}
 \mathbf E e^{\delta G/2-(\ell_\sigma+\ell_\tau)/2}\le e^{K_\beta r}.
\end{equation}

\subsection{From good contacts to all contacts}

Now condition on the two full spin configurations and all blue indicators in $Q$. The contact set is fixed. At most $16r$ contacts are incident to $\partial A$. Of the others select greedily at least $(n-16r)/56$ whose neighborhoods of incident bonds are pairwise disjoint. Each neighborhood has at most seven edges, each belonging to at most eight such neighborhoods.

For each chosen neighborhood $U$, condition also on $J$ off $U$. The conditional probability that all its magnitudes lie in $[1/2,2]$ is bounded below by some $\rho_\beta>0$. This is immediate for unit signs. For Gaussians the conditional density relative to product Gaussian measure is proportional to
\[
 \exp\left(\beta\sum_{e\in U}J_e(X_e(\sigma)+X_e(\tau))\right)
 \left(\frac{Z(0)}{Z(J_U)}\right)^2
 \prod_{e\in U}\Prob(B_e\mid J_e,\sigma,\tau),
\]
where $Z(0)$ sets just these couplings to zero and $B_e$ denotes the observed outcome. The integrand is at most $\exp(4\beta\sum_{e\in U}|J_e|)$. On a product of intervals with magnitudes in $[1,2]$, choose signs consistent with the open bonds and either sign otherwise. The same partition function comparison and the lower bounds on the required opening and closing probabilities give a positive uniform lower bound there. This proves the assertion.

For each selected contact the factor $\exp(-\delta\mathbf 1_{\rm good}/2)$ therefore has conditional mean at most $1-\rho_\beta(1-e^{-\delta/2})<1$. Iterate over the disjoint neighborhoods. The bound is uniform in the other couplings, so independence under the conditional law is unnecessary. For some $\kappa>0$ this gives
\[
 \mathbf E \exp(\kappa n-\delta G/2)\le e^{16\kappa r}.
\]
Taking square roots of this integrand and the one in \eqref{eq:good}, then applying Cauchy--Schwarz to their product, proves \eqref{eq:length} with $c_\beta=\kappa/2$.

\end{document}